\documentclass[11pt,a4paper]{article}
\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\hypersetup{pdftitle={Carry-Free Position Monoids and Simultaneous Congruence Realization for Standard d-Bonacci Words},pdfauthor={Chunqing Liu and Chuyu Liu},pdfkeywords={d-bonacci words; composition of position maps; carry-free numeration; common realization; simultaneous congruences; semidirect product}}

\title{Carry-Free Position Monoids and Simultaneous Congruence Realization for Standard \(d\)-Bonacci Words}
\author{Chunqing Liu \and Chuyu Liu}\date{}
\begin{document}\maketitle
\begin{abstract}
For the fixed point of the standard \(d\)-bonacci substitution, \(d\ge2\), we study the actual one-based occurrence-position maps and their compositions. We give one carry-free coordinate law, including the inverse numbering of each weight layer and an explicit cut formula for the composition constant. A double count of cuts yields a convolution identity for the higher-order Fibonacci numbers. The unimodular Hankel matrix of the position-shift weights makes all consecutive \(d\) shifted residues simultaneously realizable by one legal digit expansion. We compute the finite congruence quotient of the position monoid as a semidirect product and show that two inputs under \(d\) fixed prefix contexts determine its elements. The associated endpoint language has an exact projective-period automaton count and a larger two-sided syntactic group. A direct equal-length block construction yields quantitative equidistribution and an exact integral-lattice criterion, with density, for arbitrary finite families of composed positions and possibly different moduli. We distinguish these explicit constructions and comparison formulas from the classical position and numeration identities and known qualitative distribution theorems.
\end{abstract}

\section{Position, order, and a common coordinate}

A familiar feature of the Fibonacci and Tribonacci sequences of occurrence positions is that the order of composition influences a constant, while a suitable notion of total weight determines the common varying part. The classical formula is only the beginning of the question. One can ask for an exact coordinate system in which every constant is attained once at fixed weight, multiplication is literal digit concatenation, and reductions of several position maps are constrained by the \emph{same} original integer. This last requirement is essential: solving each separate congruence with a different input does not solve the joint problem.

The basic representation identities have a substantial history. Carlitz, Scoville and Hoggatt \cite[Theorems 13, 15, 16]{CSH} established Tribonacci word-function formulas, uniqueness of the compositions and constant differences of equal-weight words. Kimberling \cite[Theorem 5]{Kim} treated the Fibonacci case through Wythoff sequences; the order-dependent path constants and their fixed-weight numbering were also recorded in \cite[Theorem 1.1 and Proposition 3.1]{LLW}. For the actual three-letter substitution, the digit rule for occurrence positions is given in \cite[Theorem 5.2]{DR} and \cite[Theorem 14]{DSS}. The more general greedy prefix-decomposition theory belongs to the Dumont--Thomas numeration framework; see \cite{DT}, and \cite[\S3]{GSR} for the \(k\)-bonacci-like case.

We work only with the standard chain substitution, not arbitrary recurrences or arbitrary digit addition. After giving a closed proof of the full position monoid, we use it to obtain an explicit convolution identity, a matrix of shifted weights of determinant \(1\) or \(-1\), and the exact finite common congruence structure. A substantial qualitative precursor is the well-distributed-occurrences theorem for Arnoux--Rauzy words \cite[Theorem 4.13 of the author version]{BBDHP}; the uniform prefix distribution also follows from the general finite-group extension theorem for primitive substitutive dendric shifts \cite[Theorem 8.11]{BGP}. Section~\ref{sec:density} explains this implication precisely. Our focus is the actual carry-free block construction, its effective counting argument, and the corresponding exact tests on composed position maps, rather than a new claim of qualitative equidistribution. Related residue and Smith calculations for golden-rotation columns occur in \cite{LLF}; here the object is the simultaneous output of arbitrary compositions in one standard order, not a first-entrance matrix.

\section{The actual word and its occurrence positions}\label{sec:word}

Fix \(d\ge2\). On the alphabet \(\mathcal A=\{1,\ldots,d\}\) let \(\tau(i)=1(i+1)\) for \(i<d\), and \(\tau(d)=1\); the two symbols in \(1(i+1)\) are letters, not numbers being multiplied. Put \(T_j=\tau^j(1)\), \(U_j=|T_j|\), and \(t=\lim_{j\to\infty}T_j\). The word \(T_j\) is a prefix of \(T_{j+1}\), and \(\tau^d\) sends each letter to a word containing every letter. Thus each letter occurs infinitely often. Write \(W_i(x)\) for the one-based position of the \(x\)-th occurrence of \(i\) in \(t\), for \(x\in\mathbb N_{>0}\).

Applying the substitution to the last letter and to the preceding blocks gives the actual word identities
\begin{align}
 T_j&=T_{j-1}\cdots T_0(j+1) &&(0\le j<d), \label{shortword}\\
 T_j&=T_{j-1}\cdots T_{j-d} &&(j\ge d), \label{longword}
\end{align}
where the first product is empty for \(j=0\). Indeed \eqref{shortword} follows by induction, including \(T_0=1\); at \(j=d\) the preceding last letter \(d\) maps just to \(1\), completing the \(d\) blocks. Subsequent applications of \(\tau\) give \eqref{longword}. Lengths therefore satisfy
\begin{equation}\label{weights}
 U_j=2^j\quad(0\le j<d),\qquad U_j=\sum_{i=1}^d U_{j-i}\quad(j\ge d).
\end{equation}
These weights are strictly increasing and unbounded. A legal digit string has bits in \(\{0,1\}\) and contains no run of \(d\) ones. Unless otherwise indicated, digits are written from low to high, allowing trailing high zeros.

\begin{lemma}[Numeration and prefixes]\label{lem:prefix}
For each \(h\ge0\), the legal strings of length \(h\) have values \(\sum_{j<h}\epsilon_jU_j\) exactly the integers in \([0,U_h)\), each once. In particular every \(m\ge0\) has a unique finite legal representation up to high zeros. With these digits,
\begin{equation}\label{prefix}
 t[0,m)=\prod_{\substack{j\ {\rm decreasing}\\\epsilon_j=1}} T_j .
\end{equation}
The interval on the left denotes a zero-based half-open word interval.
\end{lemma}
\begin{proof}
The empty string is the case \(h=0\). Reading from the high end, let the leading run contain \(k<h\) ones, followed by a zero. Then \(k\le d-1\) and the remaining \(h-k-1\) digits form an arbitrary legal string. By induction the values form the interval
\[
 \left[\sum_{j=h-k}^{h-1}U_j,\quad
 \sum_{j=h-k}^{h-1}U_j+U_{h-k-1}\right).
\]
Successive intervals meet only at endpoints and leave no gap. For \(h<d\) also include the all-one string, with value \(2^h-1\); for \(h\ge d\) the final possible \(k=d-1\) has upper endpoint \(U_h\) by \eqref{weights}. This proves the value and uniqueness assertion; strict growth then covers every integer.

The same induction proves a word identity, not merely an equality of lengths. For \(m<U_h\), the first \(k\) full blocks of \(T_h\) are exactly \(T_{h-1}\cdots T_{h-k}\), by \eqref{shortword} or \eqref{longword}. The next partial block is the appropriate prefix of \(T_{h-k-1}\) of length the remaining value. Apply induction there. If \(h<d\) and all \(h\) digits equal one, the required prefix of \(T_h\) is precisely its full product of lower blocks with the last letter \(h+1\) omitted. Taking sufficiently large \(h\) proves \eqref{prefix}.
\end{proof}

For an integer \(m\) in its legal representation define the shift
\begin{equation}\label{shift}
 \Omega_r(m)=\sum_{j\ge0}\epsilon_j U_{j+r}\qquad(r\ge0).
\end{equation}
It inserts \(r\) low zeros, so \(\Omega_p\Omega_q=\Omega_{p+q}\), \(\Omega_0=\mathrm{id}\). No additive law for arbitrary integer sums is assumed.

\begin{lemma}[Actual single-letter rule]\label{lem:single}
\[
 W_i(x)-1=2^{i-1}-1+\Omega_i(x-1).
\]
In digits this is the genuine concatenation of the length-\(i\) low block \(B_i=1^{i-1}0\) with the digits of \(x-1\).
\end{lemma}
\begin{proof}
In \(t=\tau(t)\) each substituted image has exactly one \(1\), at its beginning. The length of the images of the first \(x-1\) source letters is \(W_1(x)-1\); using \eqref{prefix} it equals \(\Omega_1(x-1)\). Letter \(i\ge2\) comes only from the second position of the image of letter \(i-1\), in the original order. Thus \(W_i(x)=W_1(W_{i-1}(x))+1\). If the preceding low block is \(1^{i-2}0\), applying \(\Omega_1\) inserts a low zero, and then adding one changes only that new bit. The result is \(1^{i-1}0\) followed by the untouched input digits. Its initial \(i-1<d\) ones have weights \(1,2,\ldots,2^{i-2}\), hence value \(2^{i-1}-1\). This proves legality and the equality simultaneously.
\end{proof}

\section{The carry-free monoid and its cut identities}\label{sec:monoid}

A path \(L=\ell_1\cdots\ell_k\in\mathcal A^*\) means \(W_L=W_{\ell_1}\circ\cdots\circ W_{\ell_k}\), the rightmost map acting first. Let \(r_s=\ell_1+\cdots+\ell_s\), \(r(L)=r_k\), and let the empty word have weight zero and identity map. Define the higher-order Fibonacci numbers with the composition normalization
\[
 G_{r<0}=0,\quad G_0=1,\quad G_r=\sum_{i=1}^d G_{r-i}\ (r\ge1).
\]
Thus \(G_r=U_{r-1}\) for \(r\ge1\), by the initial values and recurrence, and \(G_r\) counts ordered compositions of \(r\) with parts at most \(d\). In particular for \(d=2\), \(U_j=F_{j+2}\), \(G_r=F_{r+1}\) (with \(F_0=0,F_1=1\)).

\begin{theorem}[Position coordinates]\label{thm:monoid}
Set \(\rho(L)=W_L(1)-1\). For every path \(L\) and every \(x\ge1\),
\begin{equation}\boxed{
 W_L(x)-1=\rho(L)+\Omega_{r(L)}(x-1),\qquad
 \rho(L)=\sum_{s=1}^k\sum_{j=1}^{\ell_s-1}G_{r_s-j}.
}\label{master}
\end{equation}
For each weight \(r\), the ranks \(\rho\) of all paths of that weight give \([0,G_r)\cap\mathbb Z\) exactly once. The free monoid of paths is isomorphic to
\[
 \mathcal S_d=\{(r,a):r\ge0,\ 0\le a<G_r\},\quad
 (r,a)\star(s,b)=(r+s,a+\Omega_r(b)).
\]
This isomorphism is \(L\mapsto(r(L),\rho(L))\); its realization by the actual functions \(W_L\) is faithful.
\end{theorem}
\begin{proof}
The low-to-high digit word attached to the composition is
\begin{equation}\label{block}
 B(L)=1^{\ell_1-1}0\,1^{\ell_2-1}0\cdots1^{\ell_k-1}0.
\end{equation}
Lemma~\ref{lem:single}, applied from the innermost map outward, proves that this block followed by the digits of \(x-1\) is the actual legal representation of \(W_L(x)-1\). Every component ends in zero and has fewer than \(d\) consecutive ones. Thus there is no carry at any join. The weight is the length of this block, and its value at zero input digits is \(\rho(L)\).

To check the rank formula with the composition-number weights, consider instead the low-to-high word \(C(L)=0\,1^{\ell_1-1}\cdots0\,1^{\ell_k-1}\), using \(G_{t-1}\) at one-based position \(t\). Delete the first zero and append a zero at the high end. This yields exactly \(B(L)\). The old position \(t\ge2\) now has index \(t-2\), with equal weight \(G_{t-1}=U_{t-2}\). Hence this first-zero code in \(G\)-weights and the last-zero code in \(U\)-weights represent the same integer, but their endpoints must not be confused. In the \(s\)-th letter the \(G\)-code's one positions run from \(r_{s-1}+2\) to \(r_s\), giving the double sum in \eqref{master}.

For \(r\ge1\), legal length-\(r\) strings ending in zero have arbitrary legal first \(r-1\) bits (low to high). By Lemma~\ref{lem:prefix} their values give \([0,U_{r-1})=[0,G_r)\) once. Splitting such a string after each zero uniquely recovers the positive parts \(\ell_s\in[1,d]\), giving an inverse to \eqref{block}. This is also the inverse rank algorithm: take the canonical digits of \(a<G_r\), pad to \(r\) bits, and split at each zero. At \(r=0\) there is just the empty path of rank zero.

Since \(B(LM)=B(L)B(M)\), the product's rank is \(a+\Omega_r(b)\), and that sum is represented by the literal joining of the legal digit blocks. The rank bijection transports the free monoid multiplication, giving closure, associativity and identity \((0,0)\) without using unrestricted additivity of \(\Omega_r\). Finally, if two actual functions agree, evaluation at \(1\) identifies their ranks, and
\[
 W_L(2)-W_L(1)=U_{r(L)}
\]
identifies weight by strict increase of \(U\), hence identifies the whole path. This is faithfulness even across different weight layers.
\end{proof}

Two consequences follow immediately. At fixed \(r,x\) the actual values \(W_L(x)\) are exactly the consecutive integers from \(1+\Omega_r(x-1)\) through \(G_r+\Omega_r(x-1)\). Moreover the image \(W_L(\mathbb N_{>0})-1\) is the cylinder of legal integers with the low \(r(L)\) digits prescribed by \(B(L)\). Its inverse simply deletes those digits and adds one after re-evaluating the remaining ones. Two such cylinders intersect precisely if their paths are prefix-comparable, and the intersection is the longer cylinder. A finite family therefore has one common integer in its images if and only if every two cylinders intersect. These statements concern the actual path blocks, including their zero boundaries; no claim is made about arbitrary overlapping digit conditions.

In the Fibonacci case the first-value rank in \eqref{master} is precisely \(\sum_{\ell_s=2}F_{r_s}=F_{r+1}-1-C_L\), where \(C_L=\sum_{\ell_s=1}F_{r_s-1}\) is the affine subtracted path constant of \cite[Theorem 1.1 and Proposition 3.1]{LLW}. The fixed-weight numbering there and its Zeckendorf cylinders \cite[Proposition 4.1]{LLW} are the two-letter predecessors of the above exact law.

\subsection{Cuts, order, and a convolution identity}

Every bit of \(B(L)\) is one except the cut positions \(r_s-1\); therefore the rank has the alternative compact form
\begin{equation}\label{cut}
 \boxed{\displaystyle \rho(L)=\sum_{j=1}^{r} G_j-\sum_{s=1}^k G_{r_s}.}
\end{equation}
In particular take a prefix \(P\) of weight \(p\), two letters \(i,j\), and any suffix \(M\). Only one cut changes when the letters are swapped. Equations \eqref{master} and \eqref{cut} give
\begin{equation}\label{swap}
 W_{PijM}(x)-W_{PjiM}(x)=G_{p+j}-G_{p+i}\qquad(x\ge1).
\end{equation}
The difference is positive for \(i<j\); hence, among permutations of any fixed multiset of letters, the increasing word maximizes the rank, and the decreasing word minimizes it. Apart from equal letters these are unique. For instance at \(d=3\), \(G_0,\ldots,G_6=1,1,2,4,7,13,24\), \(r(123)=r(321)=6\), and \(\rho(123)=51-(1+4+24)=22\), while \(\rho(321)=51-(4+13+24)=10\). Thus \(W_{123}(x)-W_{321}(x)=12\) identically. Constant exchange differences, especially for \(d=2,3\), have classical antecedents \cite{CSH,Kim} and \cite[Corollary 4.2]{LLW}; the cut form makes the entire dependence on order explicit.

\begin{corollary}[Cut convolution]\label{cor:conv}
For the composition-normalized \(d\)-bonacci numbers and every \(r\ge0\),
\begin{equation}\label{convolution}
 \boxed{\displaystyle
 2\sum_{t=0}^r G_t^2G_{r-t}
 =G_r\left(1+2\sum_{t=0}^r G_t-G_r\right).}
\end{equation}
\end{corollary}
\begin{proof}
A cut of weight \(t\), \(1\le t\le r\), occurs in precisely \(G_tG_{r-t}\) weight-\(r\) paths, by concatenating the prefix and suffix of those weights. Sum \eqref{cut} over every weight-\(r\) path. The rank bijection gives
\[
 \frac{G_r(G_r-1)}2=G_r\sum_{t=1}^rG_t-\sum_{t=1}^rG_t^2G_{r-t}.
\]
Adding the \(t=0\) term \(G_r\) gives \eqref{convolution}, including \(r=0\).
\end{proof}

For \(d=2\), put \(n=r+1\). Since \(G_r=F_{r+1}\) and \(\sum_{t=0}^rG_t=F_{r+3}-1\), \eqref{convolution} becomes the equality
\[
 \sum_{k=1}^n F_k^2F_{n-k+1}=\frac{F_n(F_{n+3}-1)}{2}.
\]
This is already recorded in OEIS A122931: Gerald McGarvey supplied the convolution on 8 November 2007 and J. M. Bergot the closed form on 16 March 2013 \cite{OEIS122931}. As an application of the cut parametrization, we give the all-order cut-counting derivation; no novelty is claimed for the Fibonacci special case, nor is global priority of the all-order identity asserted.

\section{Unimodular shift coordinates and finite quotients}\label{sec:finite}

The preceding theorem concerns exact integers. To impose common congruences on several actual functions, we retain a vector of \(d\) simultaneous shift readings rather than assigning independent digit strings to them. Write
\[
 C=\begin{pmatrix}
 0&1&0&\cdots&0\\
 0&0&1&\cdots&0\\
 \vdots&&\ddots&\ddots&\vdots\\
 0&0&\cdots&0&1\\
 1&1&\cdots&1&1
 \end{pmatrix},\quad
 b_j=(U_j,\ldots,U_{j+d-1})^{\mathsf T},\quad
 V(m)=(\Omega_0(m),\ldots,\Omega_{d-1}(m))^{\mathsf T}.
\]
Here \(C\) is a \(d\times d\) companion matrix (for \(d=2\), its rows are \(0,1\) and \(1,1\)). By the recurrence \(Cb_j=b_{j+1}\), \(\det C=(-1)^{d-1}\), and \(V(m)=\sum_j\epsilon_jb_j\). Thus \(V(\Omega_r(m))=C^rV(m)\). The row \(e_0^{\mathsf T}\) below is the first coordinate projection; \(e_0^{\mathsf T}C^j=e_j^{\mathsf T}\) for \(0\le j<d\).

\begin{lemma}[A sliding integral basis]\label{lem:H}
\begin{equation}\label{Hdet}
 \boxed{\displaystyle
 \det(U_{a+i+j})_{0\le i,j<d}
 =(-1)^{d(d-1)/2+a(d-1)}
 }\qquad(a\ge0).
\end{equation}
Thus the columns \(b_a,\ldots,b_{a+d-1}\) form an integral basis.
\end{lemma}
\begin{proof}
At \(a=0\), subtract twice row \(i-1\) from row \(i\), proceeding from \(i=d-1\) down to \(1\). All entries with \(i+j<d\) vanish in the changed rows, and those with \(i+j=d\) equal \(-1\), since \(U_d=2^d-1\). The first column is now \((1,0,\ldots,0)^{\mathsf T}\). The remaining \((d-1)\times(d-1)\) matrix is anti-triangular with anti-diagonal entries \(-1\). Reversing these columns gives the initial sign in \eqref{Hdet}. The matrix with \(a>0\) is \(C^a\) times the initial matrix, proving the formula.
\end{proof}

Let \(q\ge2\), \(R_q=\mathbb Z/q\mathbb Z\), and \(P_q=\operatorname{ord}_{\mathrm{GL}_d(R_q)}(C\bmod q)\), its actual finite matrix order. The sliding Hankel determinant and a spaced-digit construction have precise predecessors in the divisibility problem for legal numeration strings \cite[Proposition 17, proof of Theorem 14, and Corollary 19]{CRRW}. We recall the mechanism in a form that also gives uniform replaceable blocks.

\begin{lemma}[Legal realization blocks]\label{lem:blocks}
Let \(D_q=P_q\lceil(d+1)/P_q\rceil\), \(K=d(q-1)\) and \(B=P_q\lceil(KD_q+d+1)/P_q\rceil\). There exist \(q^d\) distinct legal length-\(B\) bit strings, each having both end bits zero and at most \(K\) ones, whose shifted-reading vectors \(V\) modulo \(q\) run through \(R_q^d\) exactly once. The same property holds when the blocks occupy any position in a longer digit string. In particular every vector is realized by a single integer \(m<U_B\).
\end{lemma}
\begin{proof}
Since \(H=(U_{i+j})_{0\le i,j<d}\) is unimodular, for each target solve \(Ha=u\bmod q\) with \(a_j\) represented in \(\{0,\ldots,q-1\}\). Reserve \(q-1\) distinct slots \(t\in\{1,\ldots,K\}\) for each \(j\in\{0,\ldots,d-1\}\). In the block put ones at the indices \(j+D_qt\) for the first \(a_j\) of its reserved slots and zeros elsewhere. Distances between indices of distinct slots are at least \(D_q-(d-1)\ge2\), so there are not even two consecutive ones. Index zero and index \(B-1\) are zero by the choice of \(B\). These choices give a unique block for each \(a\); since \(D_q\) is a multiple of \(P_q\), \(b_{j+D_qt}\equiv b_j\), making the reading vector \(u\). If the block is shifted by \(k\) positions, its vector becomes \(C^ku\), a permutation of all states modulo \(q\). End zeros make every such replacement compatible with legal adjacent bits.
\end{proof}

\subsection{The finite position group and its two probes}
For a modulus \(q\), define the observation of a path by its actual values after a left context \(1^j\), meaning \(j\) copies of the letter \(1\). All input integers and all observations retain their original one-based meaning.

\begin{theorem}[Exact finite congruence quotient]\label{thm:group}
The map
\begin{equation}\label{quotient}
 \Psi_q:\mathcal S_d\longrightarrow R_q^d\rtimes_C(\mathbb Z/P_q\mathbb Z),
 \qquad (r,a)\longmapsto(V(a)\bmod q,\bar r)
\end{equation}
is a surjective monoid morphism, where
\[
 (u,\bar r)(v,\bar s)=(u+C^r v,\overline{r+s}).
\]
Two paths have equal images if and only if their actual values \(W_{1^jL}(x)\) modulo \(q\) agree for every \(0\le j<d,\ x\ge1\). It is enough to compare just \(x=1\) and \(x=2\) in those \(d\) contexts. The exact number of classes is
\[
 \boxed{q^d P_q}.
\]
\end{theorem}
\begin{proof}
For \((r,a),(s,b)\in\mathcal S_d\), their joined digits are legal, so every further shift of the concatenation gives
\[
 V(a+\Omega_r(b))=V(a)+C^rV(b).
\]
This proves the homomorphism using the actual rank multiplication. For any desired vector \(u\), Lemma~\ref{lem:blocks} supplies a nonnegative integer \(a\) with \(V(a)\equiv u\). Choose arbitrarily large \(r\) in the desired class modulo \(P_q\), so \(a<G_r\). Padding with high zeros and the inverse rank algorithm yield a genuine path of weight \(r\) and rank \(a\). Thus every group state is attained, even at any sufficiently large prescribed weight in its residue class.

The observation vector of \(L\) in the \(d\) contexts is, by \eqref{master} and legality,
\begin{equation}\label{observe}
 (W_{1^jL}(x)-1)_{j=0}^{d-1}=V(a)+C^r V(x-1).
\end{equation}
The case \(x=1\) identifies \(V(a)\), and the vector difference between the two cases \(x=2,1\) is \(C^r b_0\). Since \(H=(b_0,Cb_0,\ldots,C^{d-1}b_0)\) is unimodular, equality \(C^rb_0=C^sb_0\) modulo \(q\) implies equality on every column of \(H\), by commutation with \(C\). It therefore implies \(C^r=C^s\) modulo \(q\), or \(r=s\bmod P_q\). Conversely the group state determines \eqref{observe} for every input. The count follows by surjectivity.
\end{proof}

The quotient has a particularly direct realization property. For a fixed path \(L\), its cylinder contains integers with every residue vector \(V\) modulo \(q\): writing a cylinder integer as \(a+\Omega_r(m)\), the affine map \(V(a)+C^rV(m)\) is onto by Lemma~\ref{lem:blocks}. Thus the fixed low block is not an obstacle to any admissible modular state.

\subsection{One endpoint residue: the projective clock}\label{sec:clock}

The same quotient gives two exact finite sizes of different kinds. Let
\[
 p_q=\min\{h>0:C^h=\lambda I\bmod q,\ \lambda\in R_q^\times\}.
\]
This divides \(P_q\): it is the step of the subgroup of scalar powers in the cyclic group generated by \(C\). For \(c\in R_q\) consider the language of \emph{paths}
\[
 \mathcal L_c=\{L\in\mathcal A^*:\rho(L)\equiv c\bmod q\}.
\]
Every word over the path alphabet is allowed, including the empty path. This is not the usual high-to-low digit string language in which illegal representations must be rejected. The latter is the object of the divisibility automata in \cite{CRRW}.

The scalar-period count is the path-language version of the earlier weak-period mechanism for reverse linear numeration. In particular Klaus Sutner's unpublished notes give the count \(q\pi\) for unrestricted reverse digit strings, where \(U_{n+\pi}=\lambda U_n\bmod q\) for a unit \(\lambda\).\footnote{Klaus Sutner, \emph{Notes on Divisibility and State Complexity}, incomplete author notes, \S4.2, Theorem 4.2, \url{https://www.cs.cmu.edu/~cdm/projects/divisibility.pdf}.} In the present cyclic basis this weak period is just \(p_q\). The point here is to identify the exact contextual and two-sided group of the actual composition language, with every required continuation attained by legal blocks, not to claim the generic weak-period formula.

\begin{corollary}[Endpoint state count and syntactic group]\label{cor:dfa}
The minimal deterministic finite automaton for \(\mathcal L_c\) has \(q\,p_q\) states. The two-sided syntactic monoid of \(\mathcal L_c\) is the group in \eqref{quotient}, in particular has size \(q^d P_q\).
\end{corollary}
\begin{proof}
A right continuation with group vector \(w\) accepts from \((u,r)\) precisely when
\[
 e_0^{\mathsf T}u-c+e_0^{\mathsf T}C^r w=0.
\]
Every \(w\) is available by Theorem~\ref{thm:group}. The rows of this affine function and its counterpart for \((v,s)\) are surjective onto \(R_q\), since \(C\) is invertible. Two such affine functions have identical zero fibers exactly if one is a unit multiple of the other: translate by a common zero, use equality of kernels of the two surjections, and note that every automorphism of the additive cyclic group \(R_q\) is multiplication by a unit. Thus their right languages agree precisely when
\[
 e_0^{\mathsf T} C^s=\lambda e_0^{\mathsf T} C^r,\qquad
 e_0^{\mathsf T}v-c=\lambda(e_0^{\mathsf T}u-c)
 \quad(\lambda\in R_q^\times).
\]
By the cyclic row basis \(e_0^{\mathsf T}C^j\) and commutation with \(C\), the first equation is equivalent to \(C^{s-r}=\lambda I\). There are \(p_q\) scalar phase classes, and for each, choosing a fixed representative phase gives \(q\) distinct possible offsets in the second equation, all attained. The Myhill--Nerode criterion for equality under every right continuation gives exactly \(q p_q\) states.

To identify the two-sided syntactic monoid, if two group states are different choose a right continuation vector \(w\) such that \(u+C^rw\ne v+C^s w\). If \(u\ne v\), \(w=0\) suffices; otherwise a coordinate vector distinguishes the different matrices. Choose a left context phase \(j<d\) projecting their distinct vectors to unequal first coordinates after \(C^j\). Its translation vector can be chosen to make just one of the projected coordinates equal \(c\). All left and right choices are actual paths by surjectivity. Hence two different group states are separated by some two-sided context, and equal states cannot be separated. The induced syntactic monoid is exactly the group in \eqref{quotient}.
\end{proof}

As a small example, for \(d=3,q=2\), the companion matrix has order \(4\): its characteristic polynomial modulo 2 is \((X+1)^3\), and \(C^2\ne I\) by direct multiplication. Since the only unit scalar over \(\mathbb F_2\) is \(1\), \(p_2=4\). The residue language has just eight automaton states while the full congruence group has thirty-two elements. This is the distinction between recognizing one endpoint condition and retaining all composition contexts.

For comparison, at \(d=2,q=5\), the matrix has order \(20\) but its fifth power is \(3I\bmod5\), and no smaller positive power is scalar. Thus the minimal automaton has \(25\) states, while the entire group has \(500\) elements.

\section{Effective common distribution}\label{sec:density}

A finite quotient is only part of the answer: the same residue vector must be reached by genuine integers, and it is natural to ask how often. The good blocks of Lemma~\ref{lem:blocks} give a uniform counting argument. Here \(B\) is the length of those blocks and \(Q_q=q^d\) is their number. Define
\[
 \theta=1-\frac{q^d}{2^B}\in(0,1),\qquad
 \eta=\min\left\{\frac12,\frac{-\log\theta}{2B\log 2}\right\}.
\]

\begin{theorem}[Quantitative common residues]\label{thm:density}
For every \(u\in R_q^d\) and integer \(X\ge2\),
\begin{equation}\label{uniform}
 \#\{0\le m<X: V(m)\equiv u\pmod q\}
    = \frac{X}{q^d}+O_{d,q}(X^{1-\eta}).
\end{equation}
More precisely, take any interval of \(h\) free consecutive digit positions, fix all digits outside it, and choose uniformly among all legal completions, if nonempty. The absolute difference between the probability of \(V(m)\equiv u\) and \(q^{-d}\) is at most \(\theta^{\lfloor h/B\rfloor}\). In particular this holds for the fixed-weight path numbers \([0,G_r)\), using \(h=r-1\) for \(r\ge1\).
\end{theorem}
\begin{proof}
Partition the free interval into \(k=\lfloor h/B\rfloor\) disjoint blocks of length \(B\) and ignore the leftover bits. When every bit outside a specified block is fixed, there are at most \(2^B\) legal choices inside it. All the \(q^d\) good choices are legitimate whenever the outside data admit a legal filling: the good choices begin and end in zero, so they cannot create a forbidden run across a boundary. Consequently the probability of missing the good list in that block, conditional on any outside digits for which the completion set is nonempty, is at most \(\theta\).

The events of missing any preceding blocks depend only on the digits outside the current block. Conditioning on them and averaging the preceding bound inductively shows that the proportion of legal completions with no good block is at most \(\theta^k\). No independence of the original digit blocks is being assumed.

For every completion with a good block, keep the index of its first good block and all digits outside that block. Replacing the block by any member of the good list leaves a legal completion with the same first good index and outside digits. This partitions the good completions into families of \(q^d\) elements. By construction the varied block gives each state vector exactly once modulo \(q\); at a nonzero offset it is multiplied by the invertible matrix \(C\) to the power of that offset. All outside contributions are fixed. Thus every such family has the exact uniform distribution. The possible error comes only from the completions with no good block, proving the more precise estimate.

To pass from full digit intervals to an arbitrary \(X\), consider the legal digits of \(X\), with high zeros if needed. Values are ordered lexicographically from their high end: at the largest differing position \(j\), the larger high digit contributes \(U_j\) while all lower legal digits have value at most \(U_j-1\), by Lemma~\ref{lem:prefix}. Therefore the integers \(m<X\) split disjointly according to the first high position \(j\) where a \(1\) of \(X\) is replaced by a \(0\). The higher prefix is fixed and the lower \(j\) digits vary over \emph{all} legal strings: the intervening zero removes the boundary constraint. There is at most one such interval for each \(j\), containing \(U_j\) integers.

Put \(H=\lfloor \log_2 X/2\rfloor\). All short intervals \(j<H\) contain together at most \(\sum_{j=0}^{H-1}2^j<2^H\le X^{1/2}\) integers. All other intervals have relative error at most \(\theta^{\lfloor H/B\rfloor}\); their total length is at most \(X\). The discrepancy is thus bounded in absolute value by
\[
 X^{1/2}+X\theta^{\lfloor H/B\rfloor}.
\]
Since \(\lfloor H/B\rfloor\ge \log_2 X/(2B)-2\), this is \(O_{d,q}(X^{1-\eta})\), as required.
\end{proof}

The qualitative part of this result must be distinguished from earlier, more general distribution theory. Let \(M\) be the incidence matrix of \(\tau\), with columns counting the image of a letter, and let \(\pi(m)\) be the vector of letter counts of \(t[0,m)\). Index the rows of an integral \(d\times d\) matrix \(O\) from \(0\) to \(d-1\), with row \(j\) equal to \(\mathbf{1}^{\mathsf T}M^j\), where \(\mathbf 1\) has all entries one. By \eqref{prefix}, shifting the prefix under \(\tau^j\) gives
\[
 V(m)=O\pi(m),\qquad
 H_0=O\,[\,e_1,\ Me_1,\ldots,M^{d-1}e_1\,],
\]
where \(e_1\) in this equation is the incidence-coordinate unit at letter \(1\) and \(H_0=(U_{i+j})_{0\le i,j<d}\). The integral factorization and \(|\det H_0|=1\) imply that \(\det O=\pm1\). Standard \(d\)-bonacci words are Arnoux--Rauzy words \cite[\S1]{BPT}. The well-distributed-occurrences theorem \cite[Theorem~4.13 of the author version]{BBDHP} therefore already gives every modular prefix-count vector, even under an occurrence constraint, and hence implies the state-vector surjectivity here. Moreover these words generate primitive substitutive dendric shifts; applying the finite-group unique-ergodicity theorem of \cite[Theorem~8.11]{BGP} to the onto morphism from letters defined by the columns of \(O\bmod q\) gives the qualitative uniform distribution of \(V(m)\). Indeed the uniform group-fiber measure together with the base invariant measure is invariant, and uniqueness gives the time averages of each group-fiber indicator. Thus we do not claim the qualitative statement as new. The above argument gives a self-contained explicit power-saving estimate from the legal block choices. Quantitative modular distribution for scalar digit statistics in recurrence numeration has also been developed, for instance in \cite[Theorems~1.1--1.2]{LT}; here the observables are the vector of actual shifted weights and the simultaneous composed positions below.

\section{The same input for different moduli}\label{sec:joint}

The finite state vector has a particularly transparent consequence for common realization. One may require many different composed positions, using possibly different moduli, without making a separate input choice for each.

Let \(L_1,\ldots,L_k\) be any finite list of paths (including empty or repeated paths), with weights \(r_i\) and ranks \(a_i=\rho(L_i)\). Choose integers \(q_i\ge2\), prescribe \(t_i\in\mathbb Z\), and define the integer matrix \(A\) and the full-rank integer lattice \(\Lambda\) by
\[
 A_{i,\bullet}=e_0^{\mathsf T}C^{r_i},\qquad
 D=\operatorname{diag}(q_1,\ldots,q_k),\qquad
 \Lambda=A\mathbb Z^d+D\mathbb Z^k\subseteq\mathbb Z^k.
\]
Here the matrix powers are over \(\mathbb Z\), not reduced independently for different coordinates. Put \(Q=\operatorname{lcm}(q_1,\ldots,q_k)\), \(a=(a_i)_i\), \(t_*=(t_i)_i\), and
\[
 \Delta=[\mathbb Z^k:\Lambda].
\]
\begin{theorem}[Simultaneous realization and its density]\label{thm:joint}
There is a \emph{single} positive integer \(x\) satisfying
\begin{equation}\label{jointcong}
 W_{L_i}(x)-1\equiv t_i\pmod{q_i}\qquad(1\le i\le k)
\end{equation}
if and only if \(t_*-a\in\Lambda\). If the condition holds, the natural density of such inputs is
\begin{equation}\label{jointdensity}
 \boxed{\displaystyle\frac{\Delta}{\prod_{i=1}^k q_i}}\,.
\end{equation}
Otherwise the solution set is empty. For a feasible tuple the count in \(1\le x\le X\) equals \(X\) times \eqref{jointdensity} with error \(O_{d,Q}(Q^d X^{1-\eta(d,Q)})\), using the exponent of Theorem~\ref{thm:density} at \(Q\). A solution can be chosen with \(1\le x\le U_{B(d,Q)}\).
\end{theorem}
\begin{proof}
Writing \(m=x-1\), the genuine position identity gives the entire output vector
\[
 (W_{L_i}(x)-1)_{i=1}^k=a+AV(m).
\]
A common solution therefore implies \(t_*-a\in A\mathbb Z^d+D\mathbb Z^k\). Conversely, if this inclusion holds, there is a single integer vector \(v\in\mathbb Z^d\) with \(Av\equiv t_*-a\bmod D\mathbb Z^k\). By the good-block construction choose a single legal integer \(m<U_{B(d,Q)}\) satisfying \(V(m)\equiv v\bmod Q\). Since each \(q_i\mid Q\), this \(m\) gives all the required outputs. We have not replaced the actual input by a free formal vector: the passage back to one legal integer is essential.

The homomorphism \(R_Q^d\to \mathbb Z^k/D\mathbb Z^k\) defined by \(A\) has image \(\Lambda/D\mathbb Z^k\), of order \((\prod_i q_i)/\Delta\). The nonempty fibers all have the same cardinality. By Theorem~\ref{thm:density}, each residue vector in \(R_Q^d\) has limiting proportion \(Q^{-d}\), with the stated power-saving error for its count. Summing over one fiber proves \eqref{jointdensity} and its error bound.
\end{proof}

This gives an exact Smith-form test. If \(S\in\mathrm{GL}_k(\mathbb Z)\) is the left transformation in a Smith form of \([\,A\mid D\,]\), with positive invariant factors \(s_1,\ldots,s_k\), feasibility is exactly
\[
 s_i\mid (S(t_*-a))_i\quad(1\le i\le k),\qquad
 \Delta=\prod_{i=1}^k s_i.
\]
In particular \(\Delta\) is the gcd of the maximal minors of that matrix, not an independence assumption about the output coordinates. This formulation does not claim an optimal bound for the least solution.

\begin{example}[A genuine mixed-modulus obstruction]
For \(d=3\), take the empty path followed in the list by the single letters \(1,2,3\), and use moduli \((2,4,6,2)\). The offset vector is \((0,0,1,3)\), and the four rows of the integer matrix \(A\) are
\[
 A=\begin{pmatrix}1&0&0\\0&1&0\\0&0&1\\1&1&1\end{pmatrix}.
\]
Prescribe the first three outputs modulo their moduli as \(1,2,0\). The adjusted vector in the first three coordinates must have parities \(1,0,1\), so the fourth adjusted coordinate must be even. Thus the fourth target has to be odd. This is the only relation on the residues, since the first three coordinates can be chosen freely subject to their respective congruences; the image has index \(\Delta=2\). For the target \((1,2,0,1)\) the density is \(1/48\). An actual solution is already \(x=4\): the legal low-first representation of \(m=3\) is \(110\), and direct evaluation gives
\[
 (\Omega_0(m),\ldots,\Omega_3(m))=(3,6,11,20),\qquad
 (W_{L_i}(4)-1)_{i=1}^4=(3,6,12,23).
\]
If the fourth target is changed to \(0\), each condition remains individually attainable (indeed each row is primitive modulo its modulus), but they cannot be reached by the same input. This is an obstruction with the original position maps and legal integers, not a comparison of different choices of inputs.
\end{example}

The coordinate law, the finite contextual quotient, and the simultaneous lattice criterion describe three scales of one structure. At the exact level, multiplication is concatenation of uniquely numbered legal blocks. At the finite level, the shift acts by the companion matrix and is detected by just two input values in the specified contexts. Finally, common congruence feasibility is a full-rank lattice question with a precise density among the original inputs. The bounded-pole, geometric, or cross-order realizations of other theories are not assumed here; the present conclusions concern only the standard \(d\)-bonacci substitution and its actual occurrence-position maps.

\section*{Acknowledgments}
We acknowledge the pioneering work of Leonard Carlitz on Fibonacci representations and related sequences. The authors used ChatGPT to assist with this research.

\noindent When using a result from this paper, please cite the relevant theorem and the version of the paper used.

\end{document}